\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{needspace,etoolbox}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[2]
\usepackage{booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{Ink}{HTML}{173D5B}
\definecolor{Pine}{HTML}{09635A}
\definecolor{Brick}{HTML}{8C3431}
\usepackage[colorlinks=true,linkcolor=Brick,citecolor=Pine,urlcolor=Ink,
  hypertexnames=false,bookmarksopen=true,bookmarksnumbered=true,pdfencoding=auto,
  pdftitle={The Sharp Growth Rate in Han's Question on Adjacent Fourier Coefficients},
  pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\bits}{\{-1,1\}}
\newcommand{\lp}{\ln^{+}}
\newcommand{\cI}{\mathcal I}
\newcommand{\given}{\,\middle|\,}
\title{The Sharp Growth Rate in Han's Question\\ on Adjacent Fourier Coefficients}
\author{Kun He\thanks{Renmin University of China.
    \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}.}
  \and Wenjie Jian\thanks{Beijing Institute of Technology.
    \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a Boolean function and a relevant coordinate $i$, consider the sum of
$|\wh f(T)\wh f(T\cup\{i\})|$ over sets $T$ avoiding $i$, divided by the
influence of $i$. Han asked whether the minimum of this ratio over coordinates
is bounded by a universal constant, which would imply the Fourier
entropy--influence conjecture. Shmalo gave read-once formulas for which the
minimum grows logarithmically. We prove that the largest possible minimum on
$n$ variables is $\Theta(\sqrt n/\ln n)$. The upper bound holds for the
influence-weighted average and follows from an entropy bound for subsets
chosen after observing a Fourier sample. For every sufficiently large $n$,
monotone functions invariant under cyclic shifts attain the lower bound at
every coordinate. These functions have Fourier entropy and total influence
both of order $\ln n$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Fixing one input of a Boolean function combines its Fourier coefficients
in pairs. How large can the sum of the absolute products in these pairs
be relative to the influence of the input, if we may choose which input to fix?

Let $f:\bits^n\to\bits$ and take the uniform measure on the cube.
Write $\chi_S(x)=\prod_{j\in S}x_j$, $\wh f(S)=\E[f(x)\chi_S(x)]$,
and $T+i=T\cup\{i\}$, $S-i=S\setminus\{i\}$. The influence of $i$ is
\[
 I_i=I_i(f)=\Pr[f(x)\ne f(x^{\oplus i})]
     =\sum_{S\ni i}\wh f(S)^2,\qquad I=I(f)=\sum_i I_i,
\]
where $x^{\oplus i}$ flips coordinate $i$. For $I_i>0$ put
\begin{equation}\label{eq:han}
 Q_i(f)=\frac{1}{I_i}\sum_{T\subseteq[n]\setminus\{i\}}
          |\wh f(T)\wh f(T+i)|.
\end{equation}
Han~\cite[Question~3.1, (3.18)]{Han} asked whether every Boolean function
has a coordinate for which the numerator is at most a universal constant
times $I_i$. At an irrelevant coordinate both sides vanish. We therefore
take the minimum over relevant coordinates, or equivalently delete
irrelevant inputs before minimizing. Our extremal quantity is
\[
 M(n)=\max_{f:\bits^n\to\bits,\,I(f)>0}\ \min_{i:I_i>0} Q_i(f).
\]

To see the role of the minimum, let $f^\pm$ denote the restrictions
$x_i=\pm1$. Their coefficients at $T$ are $a\pm b$, where
$a=\wh f(T)$ and $b=\wh f(T+i)$. Thus
\begin{equation}\label{eq:split}
 Q_i(f)=\frac{\sum_T|\wh{f^+}(T)^2-\wh{f^-}(T)^2|}
                   {\sum_T(\wh{f^+}(T)-\wh{f^-}(T))^2}.
\end{equation}
Gonz\'alez, MacManus and Pereyra~\cite[Proposition~5.1 and Section~5.2]{GMP}
give monotone examples in which this quotient is arbitrarily large
at one split and bounded at another. Shmalo~\cite[Theorems~1.1 and~4.1]{Read}
computed the quotient for regular alternating read-once formulas.
For every depth $k$ he constructed a monotone formula on at most
$2\cdot 7^{k-1}$ variables with $Q_i\ge k$ for \emph{every} coordinate.
This answers Han's question in the negative. We determine the magnitude
of the failure.

\begin{theorem}\label{thm:main}
There are absolute constants $c,C>0$ such that, for all sufficiently large $n$,
\[
 c\,\frac{\sqrt n}{\ln n}\ \le\ M(n)\ \le\ C\,\frac{\sqrt n}{\ln n}.
\]
The upper bound also holds with the minimum replaced by the average
$\sum_{i:I_i>0}(I_i/I) Q_i(f)$. For each such $n$, some monotone function
invariant under cyclic shifts attains the lower bound at every coordinate.
\end{theorem}

\subsection{The distribution of adjacent coefficients}

Let $S$ be a \emph{Fourier sample}, with $\Pr[S=U]=p_U=\wh f(U)^2$.
Parseval's identity gives $\sum_U p_U=1$, and
$\Pr[i\in S]=I_i$, $\E|S|=I$. For $I_i>0$ and $\alpha>0$ define
\[
 R_i(S)=\frac{|\wh f(S-i)|}{|\wh f(S)|},
 \qquad Q_{i,\alpha}(f)=\E[R_i(S)^\alpha\mid i\in S].
\]
We evaluate $R_i$ only for $i\in S$ with $p_S>0$. In particular $Q_{i,1}=Q_i$.
The following two results give the upper and lower bounds in a common form.
We use natural logarithms for entropy, so $H(f)=H(S)=\sum_{p_U>0}p_U\ln(1/p_U)$.

\begin{restatable}[Moment bound]{theorem}{momentbound}\label{thm:moments}
For every fixed $0<\alpha\le1$, every $n\ge2$ and every nonconstant
Boolean function on $n$ inputs,
\begin{equation}\label{eq:moment}
 \frac{1}{I}\E\sum_{i\in S} R_i(S)^\alpha
 =\sum_{i:I_i>0}\frac{I_i}{I} Q_{i,\alpha}(f)
 \le C_\alpha\frac{n^{\alpha/2}}{\ln n}.
\end{equation}
For fixed $0<\alpha<2$ the same upper bound holds for
$I^{-1}\E[\ind_{\{|S|\ge2\}}\sum_{i\in S}R_i(S)^\alpha]$.
\end{restatable}

\begin{theorem}[Simultaneous lower bound]\label{thm:example}
Fix $0<p<1$ and a nonnegative integer $h$. For all sufficiently large
$n$, let $\Gamma$ be any transitive permutation group on $[n]$ in which
each nonidentity element fixes at most $h$ points. There is a monotone
$\Gamma$-invariant sign $f$ with
\[
 \Pr[f=1]=p+o(1),\qquad H(f)\asymp I(f)\asymp\ln n,
\]
such that every $i\in[n]$ satisfies
\begin{equation}\label{eq:window}
 \Pr\left[c\sqrt n\le R_i(S)\le C\sqrt n,\quad
              c\ln n\le |S|\le C\ln n\given i\in S\right]\ge\frac{c}{\ln n}.
\end{equation}
The positive constants and the error bound depend only on $p,h$.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:main} from \Cref{thm:moments,thm:example}]
The minimum is at most the weighted average in \eqref{eq:moment}.
For the reverse bound take $p=1/2$ and the cyclic group, for which $h=0$.
All influences are equal and positive. Restricting the conditional
expectation to \eqref{eq:window} gives
$Q_{i,\alpha}\ge c^{1+\alpha} n^{\alpha/2}/\ln n$ simultaneously for all $i$.
Taking $\alpha=1$ proves the theorem.
\end{proof}

In particular the same sequence attains the sharp order for each fixed
$0<\alpha\le1$. The lower bound persists after deleting the singleton
terms. A second choice of symmetry, for $n=q+1$ with $q$ a prime power,
is $\mathrm{PGL}_2(\mathbb F_q)$ acting on the projective line. A fractional
linear transformation taking three distinct points to $\infty,0,1$ is
uniquely determined by prescribing its pole, zero and scale. Thus the
action is triply transitive and we may take $h=2$.

\subsection{Where the logarithm comes from}

Call $S-i$ the parent of $S$ along direction $i$. For a collection
$\mathcal D$ of pairs $(S,i)$ with $i\in S$ and $p_S>0$, Cauchy--Schwarz gives
\begin{equation}\label{eq:cs}
 \sum_{\mathcal D}p_S R_i(S)
 \le \left(\sum_{\mathcal D}p_S\right)^{1/2}
      \left(\sum_{\mathcal D}p_{S-i}\right)^{1/2}.
\end{equation}
Once singleton children are removed, the first sum is at most $I$ and
the second at most $n I$, since a nonempty parent occurs at most $n$ times.
For children of size at least a constant times $\ln n$, counting the
size of the parent improves the second estimate to $O(n I/\ln n)$.
This saves only half the required power of the logarithm.

\paragraph{The other half.}
Large contributions require $R_i$ to be large. If $R_i\ge n^{1/4}$, then
given all the other membership bits of $S$, the probability that $i$
is present is at most $n^{-1/2}$. Each such occurrence carries at least
$\frac12\ln n$ units of information. We show that for $|S|\le(\ln n)^2$
the expected number of these occurrences is $O(I/\ln n)$, giving the
missing factor in \eqref{eq:cs}. Above this degree we can afford a slowly
increasing loss, since the parents are larger still. At low degrees we
use hypercontractivity on derivatives of small support.

The difficulty is that the set of coordinates with large ratios is
chosen using the entire sample. We bound the entropy of such a selection
by successively restricting the function. A selected coordinate survives
each round with probability $1/2$. After an initial stage, the other
coordinates survive with probability only $1/8$. This isolates a selected
coordinate before its identity has been lost. Both the surviving set of
variables and the values assigned to the other variables can reveal which
coordinates were selected. We bound the first loss by comparing the two
retention probabilities, and the second by analyzing the same sequence
of restrictions in both directions.

\paragraph{A parent with many children.}
To approach equality in \eqref{eq:cs}, we want each parent to have
$\Theta(n)$ children whose coefficients have roughly equal magnitude.
An address table achieves this by reading one of $\Theta(n)$ different
data bits. Random constants on unused addresses produce parent coefficients
of the required size. We place all addresses on an upper layer of the
cube so that the table extends monotonically. A single table favors its
data bits. Taking the OR of rare copies over a transitive group distributes
the favorable pairs evenly. The copies share many variables, but their
small sets of control bits can be arranged to have bounded pairwise
intersections. This allows us to estimate the coefficients of the OR.

\subsection{Relation to Fourier entropy}

The Fourier entropy--influence (FEI) conjecture of Friedgut and
Kalai~\cite[Section~5]{FK}, in the sign convention of
\cite[p.~5]{Open}, asks whether $H(f)\le C I(f)$ for an absolute $C$.
Fixing $x_i$ decreases total influence by $I_i$ on average. An entropy
decrease of $O(I_i)$ at some relevant coordinate of every nonconstant
function would therefore prove FEI by induction. Han proposed
\eqref{eq:han} as a sufficient estimate for this step. The distinction
is between a first moment and a logarithmic cost. On the event in
\eqref{eq:window} the logarithmic cost is of order $\ln n$.
A probability of order $1/\ln n$ suffices for our moment lower bound. In fact our
examples satisfy FEI with a constant depending only on $p,h$.

The general entropy bounds illustrate the distinction. Subadditivity
bounds $H(f)$ by the sum of the binary entropies of the $I_i$
\cite[first inequality in Claim~4.1]{KMS}, giving the scale
$I+\sum_{i:I_i>0}I_i\ln(1/I_i)$ in \cite[Theorem~1]{Han}.
Kelman, Kindler, Lifshitz, Minzer and Safra~\cite[Theorem~1.3]{KKLMS}
bound low-degree entropy with a factor logarithmic in the degree
in their degree-weighted sum. Even a factor $\ln\ln n$ on degrees
of order $\ln n$ would lose sharpness in \eqref{eq:cs}.
Our entropy estimate applies directly to a subset of a Fourier sample.

For decision trees, O'Donnell, Wright and Zhou~\cite[Theorem~3]{OWZ}
proved FEI in the read-once case. For read-$k$ trees, Wan, Wright and
Wu~\cite[Theorem~1.1]{WWW} obtained the constant $9k$ in bits, which
Shalev~\cite[Theorem~9]{Shalev} improved to $O(\sqrt k)$.
The protocol viewpoint in~\cite{WWW} encodes a spectral sample using a
computing tree. Our restrictions are chosen without a computing tree.
For formulas, O'Donnell and Tan~\cite[Theorem~3]{OT} prove FEI for
read-once formulas over bounded-arity gates, covering Shmalo's examples.
Shmalo also bounds the conditional entropy of a spectral bit given all
other bits, called its \emph{erasure entropy}, at each relevant leaf of
a read-once AND--OR formula~\cite[Theorem~4.3]{Good}. His hidden-coordinate
construction~\cite[Proposition~5]{Hidden} uses a single exceptional address
to make this entropy large relative to one influence.

There is a further distinction concerning symmetry. Shmalo's reduction
to triply transitive functions~\cite[Theorem~1.1 and Corollary~1.2]{Triple}
uses odd signs of logarithmic influence. For an odd sign all even-degree
coefficients vanish, so $Q_i=0$ at every relevant coordinate.
Our construction permits asymptotic balance while retaining both parities.

We prove the moment bound in \Cref{sec:upper}, deferring the entropy
estimate to \Cref{sec:selection}. The construction occupies
\Cref{sec:construction}. In \Cref{sec:log} we use the erasure-entropy
criterion of~\cite{Step,Forms} to specify precisely which uniformity
as $\alpha$ tends to zero would be equivalent to FEI.

\section{The moment bound}\label{sec:upper}

\momentbound*

We first control the number of pairs with a large ratio. We then
apply a weighted version of \eqref{eq:cs}. Throughout this section
write $s=|S|$, $L=\ln n$, and take $n$ sufficiently large. Define
$\lp x=\max(0,\ln x)$ for $x>0$ and $\lp 0=0$.

\subsection{Charging a set chosen from the sample}

Here is the main entropy estimate, proved in \Cref{sec:selection}.
A random set $A\subseteq S$ may be specified by an arbitrary conditional
distribution given $S$. In particular its choice can use every coefficient
of $f$.

\begin{proposition}[Entropy of a selected subset]\label{prop:selection}
Let $S$ be a Fourier sample of a Boolean sign on $n$ variables and let
$A\subseteq S$ be random. Write $r=|A|$. For each $\eps>0$ there is a
constant $C_\eps$ such that
\begin{equation}\label{eq:selection}
 H(A)\le C_\eps\left(I+\E\left[s\,\lp\frac{r^2}{s}\right]\right)
              +\eps\ln(2n)\,\E r .
\end{equation}
The term in brackets is zero for $s=0$.
\end{proposition}

The last term would be too costly if we sought a bound on $H(S)$
itself. For our application, each selected bit contributes at least
a fixed multiple of $\ln n$ on the other side of the inequality.

\begin{lemma}\label{lem:charge}
For any random $A\subseteq S$,
\[
 \E\sum_{i\in A}\ln(1+R_i(S)^2)\le H(A)+I.
\]
\end{lemma}
\begin{proof}
Let $X_i=\ind_{\{i\in S\}}$ and set
$q_i=\Pr[X_i=1\mid X_1,\ldots,X_{i-1}]$.
For each fixed $a\subseteq[n]$, the product
$W_a=\prod_{i\in a} X_i/q_i$ has expectation at most one. Indeed,
each successive factor has conditional mean one if $q_i>0$, and
we take it to be zero if $q_i=0$. On $A=a$ all factors have numerator
one almost surely. Jensen's inequality gives
\[
 \E[\ln W_a\mid A=a]\le\ln\frac{1}{\Pr[A=a]}
\]
for each $a$ of positive probability. Averaging gives
$\E\sum_{i\in A}\ln(1/q_i)\le H(A)$.

Given all membership bits except $X_i$, the quantity $q_i$ is known.
If a hit is possible, its conditional probability is
$1/(1+R_i(S)^2)$ with the ratio evaluated at the set containing $i$.
Hence
\[
 \E\sum_{i\in S} q_i(1+R_i(S)^2)\le\sum_i\E q_i=I.
\]
The inequality allows for a hit of conditional probability zero.
Split the desired logarithm as $\ln(1/q_i)+\ln(q_i(1+R_i^2))$
and bound the second term by $q_i(1+R_i^2)$.
\end{proof}

Set
\[
 A_*(S)=\{i\in S:R_i(S)\ge n^{1/4}\},\qquad
 w(s)=\frac{1}{1+\lp(s/L^2)}.
\]
The weight will allow a single application of H\"older's inequality
over all large degrees.

\begin{corollary}\label{cor:count}
We have $\E[w(s)|A_*(S)|]\le C I/L$ for an absolute constant $C$.
\end{corollary}
\begin{proof}
For any $A\subseteq A_*(S)$, the left side of \Cref{lem:charge} is
at least $(L/2)\E r$. Apply \Cref{prop:selection} with $\eps=1/16$
and use $\ln(2n)\le2L$ to obtain
\begin{equation}\label{eq:firstabsorb}
 L\E r\le C_0\left(I+\E\left[s\,\lp(r^2/s)\right]\right).
\end{equation}
When $r>0$, factor $r^2/s=(rL/s)^2(s/L^2)$. For any $\eta>0$,
$2\lp u\le\eta u+C_\eta$, so
\[
 s\,\lp(r^2/s)\le \eta r L+C'_\eta\,s/w(s).
\]
Choose $A=A_*(S)$ with probability $w(s)$ given $S$, and $A=\varnothing$
otherwise. The left side in the last display vanishes when we choose
the empty set. Thus its expectation is at most $\eta L\E r+C'_\eta I$.
Taking $\eta=1/(2C_0)$ in \eqref{eq:firstabsorb} proves the claim.
\end{proof}

\subsection{Low degrees and the sum over parents}

For a function $g$ on the cube, let $T_\rho$ be the Fourier multiplier
$\rho^{|U|}$ at $U$. The special case of hypercontractivity we use
(cf.~\cite[Chapter~9]{OD}) is
$\|T_{1/\sqrt3}g\|_2\le\|g\|_{4/3}$. For completeness,
$\|a+xb\|_4^2\le a^2+3b^2$ for a uniform sign $x$, by expansion.
Applying this pointwise in the last bit and then using the triangle
inequality in $L^2$ gives
$\|u+xv\|_4^2\le\|u\|_4^2+3\|v\|_4^2$. Induction gives
$\|T_{1/\sqrt3}g\|_4\le\|g\|_2$, and duality gives the stated bound.

The derivative $\partial_i f=(f^+-f^-)/2$ has absolute value equal to
the indicator of an event of probability $I_i$. Its Fourier coefficients
are $\wh f(T+i)$. Consequently
\begin{equation}\label{eq:small}
 \sum_{S\ni i}3^{-(|S|-1)}p_S\le I_i^{3/2},
 \qquad |\wh f(\{i\})|=|\E\partial_i f|\le I_i.
\end{equation}

\begin{proof}[Proof of \Cref{thm:moments}]
Put $\beta=\alpha/2$. We work with $0<\beta<1$, first omitting singleton
children. Each summand before normalization is $p_S^{1-\beta}p_{S-i}^\beta$.
For any collection $\mathcal D$ of pairs as in \eqref{eq:cs} and positive
weights $v(S)$, H\"older's inequality gives
\begin{equation}\label{eq:holder}
 \sum_{\mathcal D}p_S^{1-\beta}p_{S-i}^\beta
 \le\left(\sum_{\mathcal D}v(S)p_S\right)^{1-\beta}
    \left(\sum_{\mathcal D}v(S)^{-(1-\beta)/\beta}p_{S-i}\right)^\beta .
\end{equation}

\paragraph{Large influences and small ratios.}
For fixed $i$, take $v=1$. The two sums on the right are at most $I_i$
and $1-I_i$. For $I_i\ge n^{-1/2}$ this bounds the contribution by
$n^{\beta/2}I_i$. The pairs for which $R_i<n^{1/4}$ also contribute at
most $n^{\beta/2}I$ in total. We may now restrict to $I_i<n^{-1/2}$
and $i\in A_*(S)$.

\paragraph{Small children.}
Put $a=1/(8\ln 3)$. For $2\le s\le aL$, \eqref{eq:small} gives
\[
 \sum_{\mathcal D}p_S
 \le 3^{aL}\sum_{i:I_i<n^{-1/2}} I_i^{3/2}
 \le n^{-1/8}I.
\]
Each nonempty parent $T$ occurs at most $n-|T|$ times, once for each
possible $i\notin T$. Hence $\sum_{\mathcal D}p_{S-i}\le n I$.
By \eqref{eq:holder} with $v=1$, the contribution is at most
$n^{\beta-(1-\beta)/8}I$.

\paragraph{Large children.}
For $s>aL$ use $v(S)=w(s)$. By \Cref{cor:count} the first sum in
\eqref{eq:holder} is $O(I/L)$. Writing $k=(1-\beta)/\beta$, we have
\[
 w(s)^{-k}\le C_\beta\frac{s-1}{L}\qquad(s>aL).
\]
Indeed, for $s\le L^2$ the left side is one, and for $s>L^2$ use
$(1+\ln u)^k\le C_k u$ with $u=s/L^2$. The second sum in
\eqref{eq:holder} is therefore at most
\[
 \frac{C_\beta}{L}\sum_{T\ne\varnothing}(n-|T|)|T|p_T
 \le C_\beta n I/L.
\]
Combining the two sums gives $O_\beta(n^\beta I/L)$.
The preceding contributions are smaller for fixed $0<\beta<1$.

Finally, when $\alpha\le1$, the singleton contribution is at most
\[
 |\wh f(\varnothing)|^\alpha\sum_i|\wh f(\{i\})|^{2-\alpha}
 \le\sum_i|\wh f(\{i\})|\le I
\]
by \eqref{eq:small}. Divide by $I$ and enlarge the constant for
the finitely many smaller dimensions.
\end{proof}

\subsection{The two endpoints}

The restriction on $\alpha$ for the full moment is necessary.
For the sign that is negative at just one point, every coordinate has
$I_i=|\wh f(\{i\})|=2^{1-n}$ and $\wh f(\varnothing)=1-I_i$.
The singleton term alone contributes $I_i^{1-\alpha}(1-I_i)^\alpha$
to $Q_{i,\alpha}$, exponentially large for fixed $\alpha>1$.

With singletons removed, the minimum and the average have different
orders of growth at $\alpha=2$. Write $Q_{i,2}^*=\E[\ind_{\{|S|\ge2\}} R_i^2\mid i\in S]$.
Cancellation of $p_S$ on its support gives
\begin{equation}\label{eq:endpoint}
 \sum_{i:I_i>0} I_i Q_{i,2}^*
 =\sum_{T\ne\varnothing}p_T\,|\{i\notin T:p_{T+i}>0\}|.
\end{equation}
For the minimum, if $I_i\ge n^{-1/2}$ for some $i$, that coordinate
has $Q_{i,2}^*\le 1/I_i\le\sqrt n$. Otherwise the low-degree estimate
above gives $\Pr[1\le s\le aL]\le n^{-1/8} I$ by the same sum
including $s=1$. Hence $\Pr[s>0]\le n^{-1/8} I+I/(aL)$, and
\eqref{eq:endpoint} gives a minimum of $O(n/L)$ by averaging.
This order is attained by \Cref{thm:example}.

For the average, take $f(x)=x_1$ except that its value at the
all-positive input is reversed. Then, with $\delta=2^{1-n}$,
$\wh f(T)=\ind_{\{T=\{1\}\}}-\delta$. All coefficients are nonzero
for $n\ge2$, and $I_1=1-\delta$, $I_i=\delta$ for $i>1$.
The term $T=\{1\}$ in \eqref{eq:endpoint} alone gives a weighted
average of at least $(n-1)(1-\delta)^2/(1+(n-2)\delta)$.
This is of order $n$, matching the upper bound $n\Pr[s>0]/I\le n$.

\section{Entropy after selecting part of a Fourier sample}\label{sec:selection}

We prove \Cref{prop:selection}. Think of the elements of $A$ as marked
points of $S$. In each round we keep half the marks in expectation.
If the surviving coordinates were chosen by an independent fair mask,
the surviving marks would retain at least half their entropy given the
mask. We will thin the unmarked coordinates faster, at the cost of
revealing some information about the marks. At the end we want a
surviving mark usually to be the only point of the remaining sample.
Its entropy can then be estimated using just the singleton bound in
\eqref{eq:small}.

\subsection{A restriction in both directions}

Consider a sign $g$ and a sample from its squared Fourier coefficients.
To fix input $i$, let $T$ be the current sample with $i$ removed, and put
\[
 a=\wh g(T),\qquad b=\wh g(T+i),\qquad
 q=\frac{b^2}{a^2+b^2},\qquad
 L_\sigma=\frac{(a+\sigma b)^2}{a^2+b^2}\quad(\sigma=\pm1).
\]
Draw $\sigma$ with probability $L_\sigma/2$, restrict $g$ to $x_i=\sigma$,
and take $T$ as the new sample. Zero denominators may be assigned an
arbitrary fair transition, as they are never encountered on paths of
positive probability. The transition depends on $T$ alone once $g,i$
are fixed. The joint mass of $(T,\sigma)$ is $(a+\sigma b)^2/2$.
It follows that $\sigma$ is fair and the conditional sample has the
Fourier law of the restriction.

\begin{lemma}\label{lem:batch}
Fix any list of distinct inputs and perform these transitions in order,
starting from a Fourier sample $U$ of $g$. Let $U'$ be the final sample,
$D=|U|-|U'|$, and $Z$ the product of the successive $L_\sigma$.
Then
\begin{equation}\label{eq:batch}
 \E\left[\ind_{\{U'\ne\varnothing\}}Z^{1/6}5^{-5D/6}\right]
 \le\Pr[U\ne\varnothing].
\end{equation}
\end{lemma}
\begin{proof}
Write $W$ for the sum of the successive $q$'s. Going forward,
condition on $U$ and all assignments so far. The expected value of
the next factor is
$\tfrac12(L_+^2+L_-^2)=1+4q(1-q)\le e^{4q}$. Iterating yields
\[
 \E[\ind_{\{U\ne\varnothing\}} Z e^{-4W}]\le\Pr[U\ne\varnothing].
\]

Now condition on all assignments and $U'$, and restore the deleted
membership bits in reverse order. Just before restoring a bit, the
sample $T$ just after its deletion is known, as is the function $g$
just before that deletion. Given the earlier assignments, the two
possible samples $T,T+i$ had masses $a^2,b^2$. They gave the observed
assignment the same likelihood. They also give all subsequent observations
the same likelihood because they pass to the same state. Thus the
conditional probability of restoring a hit is still $q$, which is
known before the bit is restored. For its indicator $J$ we have
$\E[5^{-J}\mid\text{reverse history}]=1-4q/5\le e^{-4q/5}$. Consequently
\[
 \E[\ind_{\{U'\ne\varnothing\}}5^{-D} e^{4W/5}]
 \le\Pr[U'\ne\varnothing].
\]
Apply H\"older with weights $1/6$ and $5/6$. The factors involving $W$
cancel, and $U'\subseteq U$ gives \eqref{eq:batch}.
\end{proof}

\subsection{Two laws for the masks}

We can assume $I>0$. Partition the event $r>0$ by rounding $s,r$ up
to powers of two $d,\ell$, respectively. In a fixed group of probability
$m>0$,
\[
 d/2<s\le d,\qquad \ell/2<r\le\ell\le d,\qquad m\le\Pr[s>0]\le I.
\]
Choose a constant $B\ge2$ later. Let
\[
 D_0=\max(1,\ell^2/d),\qquad
 K=2^{\lceil\log_2(B\sqrt{d/D_0})\rceil},\qquad
 T_*=D_0 K,\qquad h_*=\log_2 T_* .
\]
All three scales are powers of two. The first $\log_2 D_0$ rounds
reduce the expected counts to at most $d/D_0$ points and $\ell/D_0$
marks. At this point the square of the latter bound is at most the
former. The next $\log_2 K$ rounds isolate marks using different
retention rates. In particular
\begin{equation}\label{eq:scale}
 B\max(\sqrt d,\ell)\le T_*<2B\max(\sqrt d,\ell),\qquad
 K\ell\le 2Bd.
\end{equation}

Under the reference law $\PP$, draw the original pair $(S,A)$
without conditioning. Under the comparison law $\QQ$, condition the
pair on the fixed group. In each round select a subset of the remaining
inputs (the mask) by independent coin flips with the following probabilities.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
& $\PP$, all inputs & $\QQ$, marked & $\QQ$, unmarked\\
\midrule
First $\log_2 D_0$ rounds & $1/2$ & $1/2$ & $1/2$\\
Last $\log_2 K$ rounds & $1/8$ & $1/2$ & $1/8$\\
\bottomrule
\end{tabular}
\end{center}
Apply the transitions of \Cref{lem:batch} to all discarded inputs in
increasing order, using the same rule under both laws. The public record
$Y_j$ consists of all masks and assignments through round $j$, with
$Y_0$ empty. Write $g_j$ for the resulting restriction and $S_j,A_j$
for the projections of $S,A$ onto the remaining inputs. Let their sizes
be $s_j,r_j$, respectively. At $j=0$ these are the original objects.

Let $t_j$ be the survival probability of a coordinate through round $j$
under $\PP$. Thus $t_0=1$ and $t_{h_*}=1/(D_0 K^3)$. Under $\PP$ the
masks ignore the sample, so conditionally on $Y_j$ the law of $S_j$
is the Fourier law of $g_j$, and $\E_\PP s_j=t_j I$. Under $\QQ$,
conditioning on $(S,A)$, survival events are independent across inputs
since the assignments never change the marks on surviving inputs. Hence
\begin{equation}\label{eq:sizes}
 \E_\QQ r_j=2^{-j}\E_\QQ r,\qquad
 \E_\QQ s_j\le 2^{-j}\ell+t_j d.
\end{equation}

On the full history $(S,A,Y_j)$ the density $\Lambda_j=d\QQ/d\PP$ satisfies
\begin{equation}\label{eq:density}
 \Lambda_j\le m^{-1}e^{B_j},\qquad
 B_j=(\ln4)\!\sum_{\log_2 D_0<k\le j}r_k,\qquad
 \E_\QQ B_j\le(\ln4)\ell/D_0 .
\end{equation}
Indeed, only a surviving mark in the second stage increases a mask
likelihood, by a factor four. The assignment kernels cancel.
We will use the following consequence twice. For any nonnegative random
variable $U$ on this history with $\E_\PP U\le I$, and any event $E$
on which $U>0$ almost surely under $\QQ$,
\begin{equation}\label{eq:change}
 \int_E\ln U\,d\QQ\le 1+\ln(I/m)+\E_\QQ B_j .
\end{equation}
On $E$, $\QQ$-almost surely, write $\ln U=\ln(I \Lambda_j)+\ln(U/(I \Lambda_j))$.
Bound the first term by the nonnegative $\ln(I/m)+B_j$ and the second
by $U/(I \Lambda_j)$, whose integral under $\QQ$ is at most one.
Both bounds are nonnegative, so their integrals can be taken over the
whole space. Using $I$ in this
comparison matters for a sign that is nearly constant.

\subsection{The cost of the public record}

Set $\mathcal H_j=H_\QQ(A_j\mid Y_j)$ and
$F=1+\ell/D_0+\ln(I/m)$. We claim that
\begin{equation}\label{eq:round}
 \tfrac12\mathcal H_{j-1}\le\mathcal H_j+
 C\big(\E_\QQ s_{j-1}+F\big).
\end{equation}
We use the elementary fact that the information an observation gives
about hidden data is at most the expected relative entropy of its
conditional law from any fixed comparison law. The difference is the
relative entropy of the marginal observation from the comparison law.
This also holds conditionally, allowing the comparison law to depend
on the information already public.

\paragraph{Revealing the mask.}
Given $Y_{j-1}$, generate a candidate set $C_j$ by independent fair
coins, independently of all hidden data. Keep every candidate in
the first stage. In the second stage keep every marked candidate
and independently keep each other candidate with probability $1/4$.
This generates the prescribed mask $M_j$ under $\QQ$, with
$A_j=A_{j-1}\cap C_j$. The candidate set is an auxiliary device and
is omitted from $Y_j$ and \eqref{eq:density}.

By the chain rule,
$H_\QQ(A_j\mid Y_{j-1},C_j)\ge\mathcal H_{j-1}/2$.
Indeed, expand the membership bits of $A_{j-1}$ at the positions
in $C_j$, in order. Conditioning each on \emph{all} earlier membership
bits of $A_{j-1}$ can only reduce it, and each term then appears with
probability $1/2$. Revealing $M_j$ as well costs nothing in the first
stage. In the second stage compare to independently keeping each
candidate with probability $1/4$. Given $C_j,A_j$ this costs
$r_j\ln4$ in relative entropy, since those $r_j$ candidates are forced
to survive. Dropping $C_j$ from the conditioning can only increase
entropy. We conclude that
\[
 H_\QQ(A_j\mid Y_{j-1},M_j)\ge
 \tfrac12\mathcal H_{j-1}-(\ln4)\E_\QQ r_j.
\]

\paragraph{Revealing the assignments.}
First distinguish whether $r_j>0$, at cost at most $\ln 2$. If $r_j=0$
the set is known. On $E=\{r_j>0\}$ the information
revealed about $A_j$ is at most that revealed about $(S,A)$,
given the previous record, mask and event. For fixed such data the
density of the assignments relative to independent fair signs is the
product $Z$ from \Cref{lem:batch} for this round. The event is already
determined before drawing the signs. Thus the additional cost, weighted
by $\QQ(E)$, is at most $\E_\QQ[\ind_E\ln Z]$.

Let $D=s_{j-1}-s_j$ and set $U=\ind_{\{s_j>0\}}Z^{1/6}5^{-5D/6}$.
Under $\PP$, conditional on $Y_{j-1},M_j$, we may apply \Cref{lem:batch}.
Averaging yields $\E_\PP U\le\PP(s_{j-1}>0)\le I$.
On $E$ we have $\ln Z=5D\ln 5+6\ln U$. Hence \eqref{eq:change}
bounds the assignment cost by $C(\E_\QQ s_{j-1}+F)$, including the
initial binary distinction. Together with the mask estimate this proves
\eqref{eq:round}.

Multiply \eqref{eq:round} by $2^j$ and sum. In \eqref{eq:sizes} the
terms $2^jt_{j-1}$ equal two in the first stage and decrease geometrically
after the first round of the second stage. Therefore
\begin{equation}\label{eq:iterate}
 H_\QQ(A)\le T_*\mathcal H_{h_*}
   + C\big(d(1+\ln D_0)+\ell h_*+T_*F\big).
\end{equation}

\subsection{The last round and the group label}

Write $h=h_*$ for this paragraph. Given $Y_h$, distinguish three cases
at a cost of at most $\ln3$. If $r_h=0$, nothing remains to describe.
If $r_h>0$ and $s_h=1$, then $A_h=S_h$. Use the singleton probabilities
$p_{g_h}(\{i\})=\wh{g_h}(\{i\})^2$ as a subprobability distribution.
The expected negative log of such a distribution bounds entropy by
normalization and nonnegativity of relative entropy. To bound this
cost, put $U=p_{g_h}(S_h)^{-1/2}$ on $s_h=1$ and zero elsewhere,
ignoring null histories. Absolute continuity guarantees positive
denominators. The reference law and \eqref{eq:small} give
\[
 \E_\PP U=\E_\PP\sum_i|\wh{g_h}(\{i\})|
 \le \E_\PP I(g_h)=t_h I.
\]
By \eqref{eq:change} the contribution from this case, with its
probability included, is at most $C F$.

In the last case $r_h>0$ and $s_h\ge2$. Use the weights $(2n)^{-|a|}$
for nonempty sets $a$, which sum to at most $e^{1/2}-1<1$.
Given $S,A$ and survival of a particular mark, the probability that
any other point of $S$ survives is at most
\[
 \frac{\ell}{T_*}+\frac{d}{D_0K^3}\le B^{-1}+B^{-2}.
\]
Here $K\ge B\sqrt{d/D_0}$ and $D_0\le d$. Sum over marks, each
surviving with probability $1/T_*$. This proves
\begin{equation}\label{eq:terminal}
 T_*\mathcal H_{h_*}\le C T_*F+
    (B^{-1}+B^{-2})\ln(2n)\,\E_\QQ r.
\end{equation}

\begin{proof}[Completion of the proof of \Cref{prop:selection}]
Fix $B$ so that $B^{-1}+B^{-2}\le\eps$.
In \eqref{eq:iterate} and \eqref{eq:terminal}, $T_*\ell/D_0=K\ell\le 2Bd$.
We also have
\[
 T_*(1+\ln d)+\ell h_*\le C_B d(1+\ln D_0).
\]
Indeed $T_*<2B\sqrt{dD_0}$ and $\ell\le T_*$. Split
$\ln d=\ln D_0+\ln(d/D_0)$ and use the boundedness of
$u^{-1/2}\ln u$ on $u\ge1$. To sum the remaining logarithm over groups,
write
\[
 \ln(I/m)\le 3\ln d+\lp\frac{I}{m d^3}.
\]
The positive part, multiplied by $m T_*$, is at most
$T_*I/(e d^3)\le 2BI/(e d^2)$ by $x\lp(y/x)\le y/e$.
There are $1+\log_2 d$ possible $\ell$ for each dyadic $d$,
so these terms sum to $O_B(I)$. All the terms of order $d(1+\ln D_0)$
average to at most $C_B(I+\E[s\lp(r^2/s)])$ because $d<2s$ and
$D_0\le\max(1,4r^2/s)$.

It remains to account for the group label. Given $r>0$, encode
$(d,\ell)$ using probabilities proportional to $d^{-2}$ on all
dyadic pairs $\ell\le d$. The normalizing sum is finite, so the cost,
weighted by $\Pr[r>0]$, is $O(\E s)$. For the binary distinction
$r>0$, let $a\le1/2$ be the minority output probability. Then
$\Pr[r>0]\le\Pr[s>0]=4a(1-a)$, so its binary entropy is
$O(a\ln(1/a))$. This is $O(I)$ as well. In fact, for uniform input $x$,
the chain rule and independence give
\[
 a\ln(1/a)\le H(f(x))
 =\sum_{i=1}^n\cI(f(x);x_i\mid x_1,\ldots,x_{i-1})
 \le\sum_{i=1}^n\cI(f(x);x_i\mid x_{-i})=(\ln2)I,
\]
where $\cI$ denotes mutual information. The last equality holds
because, given the other inputs, the output is either fixed or a fair
bit. Combining the label and within-group bounds gives \eqref{eq:selection}.
\end{proof}

\section{A monotone construction with transitive symmetry}\label{sec:construction}

We prove \Cref{thm:example}. Fix $p,h,\Gamma$ as in the theorem, put
$N=|\Gamma|$ and set $\lambda=-\ln(1-p)$. We have
$n\le N\le n^{h+1}$. The lower bound follows from transitivity, and
a group element is determined by its values on any $h+1$ distinct
points. Constants in this section may depend on $p,h$.

We take the OR of $N$ copies of one monotone function, each of expectation
about $\lambda/N$. Our first task is to design a copy whose Fourier
coefficients have many of the desired pairs. We next identify which
coefficients survive the OR and deduce the lower bound from an
approximation on just these frequencies. The last two subsections
prove the approximation and the entropy estimate.

\subsection{A monotone address table}

Take the largest positive multiple $m$ of four for which
$\binom{m}{3m/4}\le n/8$, and put
\[
 \ell=3m/4,\qquad B=\binom m\ell,\qquad M=\lfloor B/2\rfloor .
\]
Here and below $n$ is sufficiently large. The ratio
$\binom{m+4}{\ell+3}/\binom m\ell$ is bounded by an absolute constant,
so $M\asymp B\asymp n$. By Stirling's formula,
\begin{equation}\label{eq:address-size}
 \log_2 n=m h_2(3/4)+O(\log_2 m),\qquad
 h_2(t)=-t\log_2 t-(1-t)\log_2(1-t).
\end{equation}
Choosing a layer above the middle makes its upper tail comparable to
the layer itself. We will also use $h_2(3/4)>1/2$.

On $m$ address bits $y$ and $M$ data bits $x$, define a zero-one
function $g(y,x)$. If the number of positive address bits exceeds $\ell$,
output one. Below $\ell$, output zero. At $M$ distinct addresses on
layer $\ell$ output $(1+x_j)/2$, using each $j$ once. At the remaining
$B-M$ addresses on that layer output constants in $\{0,1\}$.
Distinct addresses on the layer are incomparable, so $g$ is monotone
for any choice of the constants. Its mean $\rho$ satisfies
\begin{equation}\label{eq:rho}
 \tfrac12 M2^{-m}\le \rho\le
 2^{-m}\sum_{k=\ell}^m\binom mk\le\tfrac32 B2^{-m},
\end{equation}
since consecutive terms of the sum decrease by a factor at least three.

\begin{lemma}\label{lem:address}
One can choose the constants and a family $\mathcal T$ of at least
$c2^m$ subsets of the address bits such that
\[
 c\sqrt M\,2^{-m}\le|\wh g(T)|\le C\sqrt M\,2^{-m}
 \qquad (T\in\mathcal T).
\]
For every address frequency $T$ and data bit $j$,
$|\wh g(T+j)|=2^{-m-1}$. Every coefficient involving at least two
data bits is zero.
\end{lemma}
\begin{proof}
Choose the constants independently and uniformly. For fixed $T$,
$Y=2^m\wh g(T)$ is a deterministic number plus half a sum of
$B-M$ independent fair signs. Thus $\E Y^2\ge M/4$ and
$\E Y^4\le3(\E Y^2)^2$, by expanding the fourth power.
Cauchy--Schwarz on the event $Y^2\ge\E Y^2/4$ gives it probability
at least $3/16$. By averaging, fix the constants so that at least
this fraction of all $T$ have $|Y|\ge\sqrt M/4$.
By Parseval, $\sum_{T\subseteq[m]}\wh g(T)^2\le\rho$.
By \eqref{eq:rho}, at most an $O(C^{-2})$ fraction exceed
$C\sqrt M\,2^{-m}$ in magnitude. Take $C$ sufficiently large.

The coefficient of $x_j$ as a function of $y$ is half the indicator of
a single address. Its Fourier coefficients all have magnitude $2^{-m-1}$.
The table is affine in the data bits, proving the last assertion.
\end{proof}

\subsection{Placing the copies}

Use $r$ additional bits for an AND gate and $a$ more for a threshold,
where
\[
 r=\left\lfloor\log_2(N\rho/\lambda)\right\rfloor,\qquad
 \delta=2^{-r},\qquad a=\lceil\log_2 n\rceil.
\]
Equations \eqref{eq:address-size} and \eqref{eq:rho} give
$\log_2(n\rho)=(2h_2(3/4)-1)m+O(\log_2 m)$, so
$r\asymp m\asymp\ln n$. To tune the mean, take
$v=2^{-a}\lceil 2^a\lambda/(N\delta\rho)\rceil$.
Since $\lambda/(N\delta\rho)\in(1/2,1]$, we have $1/2<v\le1$.
The top $v2^a$ binary strings in numerical order form such a monotone
event of probability $v$, with positive signs representing ones.

The AND, threshold and address bits together form a control set $U$
of size $u=r+a+m=O(\ln n)$. We choose $U$ so that
\begin{equation}\label{eq:overlap}
 |\gamma U\cap\gamma' U|\le b\qquad(\gamma\ne\gamma'\text{ in }\Gamma)
\end{equation}
for a constant $b$ depending only on $h$. Draw a uniform $u$-subset.
For a nonidentity $\pi\in\Gamma$, at most $h$ of the edges
$x\mapsto\pi x$ are loops. If $|U\cap\pi U|\ge h+4k$, the edges
contained in $U$ include $k$ vertex-disjoint nonloops, since choosing an
edge discards at most four directed edges incident to its endpoints.
There are at most $n^k$ choices for these edges, each contained in $U$
with probability at most $(u/n)^{2k}$. Taking $k=h+2$ gives
$N(u^2/n)^k=o(1)$. Apply the union bound and take
$\pi=\gamma^{-1}\gamma'$ to get \eqref{eq:overlap} with $b=h+4k$.

Place the $M$ data bits at arbitrary distinct positions outside $U$.
Let $W$ be the product of the AND, the threshold and $g$, and let
$W_\gamma$ denote the copy obtained by relabeling positions by $\gamma$.
Use subscripts $\gamma$ for all the corresponding sets of positions.
The control set $U_\gamma$ consists of the AND bits $G_\gamma$,
the threshold bits and the address bits. Write $\mathcal X_\gamma$
for the data positions. Define
\begin{equation}\label{eq:or}
 Z=\sum_{\gamma\in\Gamma}W_\gamma,\qquad
 f=2\ind_{\{Z>0\}}-1,\qquad
 \tau=\E W_\gamma=\delta v\rho,\qquad N\tau=\lambda+o(1).
\end{equation}
This sign is monotone and $\Gamma$-invariant. Let $E_\gamma$ be the
event that both gates pass and the address has at least $\ell$ positive
bits. Importantly, $E_\gamma$ uses only $U_\gamma$. We have
\begin{equation}\label{eq:envelope}
 W_\gamma\le\ind_{E_\gamma},\qquad
 \Pr(E_\gamma)\le C/N,\qquad
 \delta 2^{-m}\asymp 1/(NM).
\end{equation}
The data of one copy may include controls or data of many others.

\subsection{The coefficients that yield the lower bound}

For each $\gamma$, take any $J\subseteq G_\gamma$ of size at least
$r/3$ and any relabeled frequency $T\in\mathcal T_\gamma$ from
\Cref{lem:address}. Use the empty frequency on the threshold bits.
Form the pairs
\[
 P=J\cup T,\qquad S=P+i,\quad i\in\mathcal X_\gamma .
\]
Write $\mathcal F_\gamma$ for the set of all their endpoints.
Each frequency in this set is contained in $U_\gamma$ together with
at most one data position. It contains at least $r/3>b+1$ positions
of $G_\gamma$. By \eqref{eq:overlap} it cannot be in the Fourier
support of any other copy, or in any other $\mathcal F_{\gamma'}$.
Within one copy each child identifies its unique data position and
its parent. Each parent occurs in exactly $M$ pairs.

Set $a_\gamma(R)=2e^{-\lambda}\wh W_\gamma(R)$ and
$t=e^{-\lambda}\delta v2^{-m}\asymp1/(NM)$. Every Fourier coefficient
of the AND is $\delta$, and the threshold has mean $v$. Thus
\Cref{lem:address} gives
\begin{equation}\label{eq:ideal}
 c_0\sqrt M\, t\le |a_\gamma(P)|\le C_0\sqrt M\,t,
 \qquad |a_\gamma(S)|=t .
\end{equation}
At least half the subsets of $G_\gamma$ have size at least $r/3$.
If there are $K$ pairs in total, then
\begin{equation}\label{eq:total}
 K t^2\asymp N\,2^r2^m M t^2\asymp 1.
\end{equation}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
  point/.style={draw=Ink,very thick,rounded corners=2pt,fill=Ink!4,
               inner sep=5pt,minimum width=2cm},
  branch/.style={draw=Pine,thick,->}]
  \node[point] (p) at (0,1.42) {$P=J\cup T$};
  \node[point] (a) at (-3.55,0) {$P+i_1$};
  \node[point] (b) at (-1.05,0) {$P+i_2$};
  \node at (1.25,0) {$\cdots$};
  \node[point] (d) at (3.55,0) {$P+i_M$};
  \foreach \v in {a,b,d} \draw[branch] (p.south) -- (\v.north);
  \node[anchor=west,text=Ink] at (1.35,1.42) {\small squared size $\asymp M t^2$};
  \node[text=Ink] at (0,-0.69) {\small $M$ distinct children, each of squared size $t^2$};
\end{tikzpicture}
\caption{The target coefficients in one copy. The set $J$ identifies
the copy and $T$ indexes an address frequency. The squared size of the
parent is comparable to the sum for all its children. A large error
at the parent can therefore account for discarding all $M$ pairs.}\label{fig:pairs}
\end{figure}

The factor $e^{-\lambda}$ in the target is the limiting probability
that no other copy fires. We justify the following approximation below.

\begin{proposition}\label{prop:approx}
The function in \eqref{eq:or} satisfies $\Pr[Z=0]=e^{-\lambda}+o(1)$,
$H(f)=O(\ln n)$, and
\begin{equation}\label{eq:approx}
 \sum_{\gamma\in\Gamma}\ \sum_{R\in\mathcal F_\gamma}
       |\wh f(R)-a_\gamma(R)|^2=o(1).
\end{equation}
\end{proposition}

\begin{proof}[Proof of \Cref{thm:example} assuming \Cref{prop:approx}]
Discard a pair if its parent error exceeds $c_0\sqrt M\,t/2$ or its
child error exceeds $t/2$. As illustrated in \Cref{fig:pairs}, the number
discarded times $t^2$ is at most $\max(4/c_0^2,4)$ times the sum in
\eqref{eq:approx}. Indeed a bad parent costs at least $c_0^2 M t^2/4$
in that sum, and a bad child at least $t^2/4$. The endpoints of the
two types are disjoint. By \eqref{eq:total}, the surviving children
therefore have total true mass bounded below by a positive constant.
On each surviving pair,
\[
 |\wh f(S)|\in[t/2,3t/2],\qquad R_i(S)\asymp\sqrt M\asymp\sqrt n,
 \qquad r/3\le |S|\le u+1 .
\]
These children give $I(f)=\Omega(\ln n)$ and, since their individual
masses are $O((NM)^{-2})$, also $H(f)=\Omega(\ln n)$.

Flipping a control bit changes $W_\gamma$ with probability at most
$2\tau$, since at least one of the two endpoints must have value one.
Summing over data bits of this copy gives exactly $\delta v M2^{-m}$,
as each bit is read at just one address. A change in the OR requires
a change in some copy. Thus
\[
 I(f)\le N(2u\tau+\delta v M2^{-m})=O(\ln n).
\]
The entire collection of surviving pairs is invariant under relabeling
by $\Gamma$, including the conditions on the errors. Transitivity
therefore gives the same surviving child mass for each deleted
coordinate, at least $c/n$. Since $I_i=I/n>0$, division gives
\eqref{eq:window}. The probability and entropy upper bound follow
from \Cref{prop:approx}.
\end{proof}

\subsection{Conditioning on a copy}

For small $\lambda$ one could first approximate $f$ by $2Z-1$.
Indeed, for different copies $\gamma,\beta$,
$\Pr(E_\gamma\cap E_\beta)\le2^b\Pr(E_\gamma)\Pr(E_\beta)$ by
conditioning on their common controls. Thus
\[
 \|f-(2Z-1)\|_2^2\le4\E[Z(Z-1)]=O_h((N\tau)^2),
\]
since $\Pr(E_\gamma)\le C\tau$ with $C$ absolute. For a prescribed
output probability the quadratic error need not be small enough.
Instead, we estimate the effect of the other copies on each
$\mathcal F_\gamma$.

For $\mathcal A\subseteq\Gamma$ let $B_{\mathcal A}$ be the indicator
that none of the copies in $\mathcal A$ fires. Fix $\gamma\notin\mathcal A$.
The following bound is uniform even for atypical values of the controls.

\begin{lemma}\label{lem:quiet}
Suppose $\gamma\notin\mathcal A$. Fix arbitrary values on any subset of $U_\gamma$ and on at most one
additional position. For every unfixed $i$, under this conditioning,
\begin{equation}\label{eq:flip}
 \Pr[B_{\mathcal A}(x)\ne B_{\mathcal A}(x^{\oplus i})]
 \le C u/n .
\end{equation}
In particular, the conditioning changes the mean of $B_{\mathcal A}$
by at most $C u^2/n$.
\end{lemma}
\begin{proof}
By transitivity, each position belongs to $Nu/n$ control sets.
For a copy $\beta\in\mathcal A$ having $i$ as a control, a change
requires $E_\beta$ at one of the two endpoints. At most $b+2$
controls of $\beta$ are specified, including the value at $i$,
so each endpoint has probability at most $2^{b+2}\Pr(E_\beta)=O(1/N)$
of satisfying the event. For a copy using $i$ as data, the AND must
pass and the address must be the unique one reading $i$. This costs
at most $2^{b+1}\delta 2^{-m}=O(1/(Nn))$ under the conditioning.
Summing over copies proves \eqref{eq:flip}. Reveal the prescribed
positions one at a time. At each step the two conditional means for
the next bit differ by at most the bound in \eqref{eq:flip}, by coupling
all remaining bits identically. There are at most $u+1$ steps.
\end{proof}

Given $U_\gamma$ (meaning the inputs on that set), $W_\gamma$ is
constant or depends on just one further bit. Reveal that bit if needed.
The last assertion of \Cref{lem:quiet}, multiplied by the now known
$W_\gamma$ and averaged, yields
\[
 \left|\E B_{\mathcal A\cup\{\gamma\}}-(1-\tau)\E B_{\mathcal A}\right|
 =\left|\E[W_\gamma(B_{\mathcal A}-\E B_{\mathcal A})]\right|
 \le C\tau u^2/n.
\]
Adding the copies in any order gives
$|\Pr[Z=0]-(1-\tau)^N|\le CN\tau u^2/n=o(1)$.
In particular, $\Pr[Z=0]\to e^{-\lambda}$.

Now write $B_\gamma=B_{\Gamma\setminus\{\gamma\}}$.
Removing one copy changes the probability of no occurrence by at most
$\tau$. Thus, under any conditioning allowed in \Cref{lem:quiet},
the conditional mean of $B_\gamma$ differs from $e^{-\lambda}$
by at most some $\eps_n=o(1)$, uniformly in the copy and assignment.
Write
\begin{equation}\label{eq:decomp}
 f=1-2B_\gamma+2e^{-\lambda}W_\gamma+2F_\gamma,\qquad
 F_\gamma=W_\gamma(B_\gamma-e^{-\lambda}).
\end{equation}
We bound the coefficients of $F_\gamma$ on the controls and on the
controls plus a single data bit. Given $U_\gamma$, we have
\[
 |\E[F_\gamma\mid U_\gamma]|\le\eps_n\ind_{E_\gamma}.
\]
If the address reads data bit $j$, the same bound holds for
$|\E[x_j F_\gamma\mid U_\gamma]|$, by first giving the value of $x_j$.
For every other data position $i$, condition also on the bit read,
if any. Now $W_\gamma$ is fixed, and the conditional mean of $x_i B_\gamma$
is half the difference of the two conditional means of $B_\gamma$
at $x_i=\pm1$. By \eqref{eq:flip},
\[
 |\E[x_i F_\gamma\mid U_\gamma]|\le C(u/n)\ind_{E_\gamma}
\]
for these positions. The sharper bound is needed because there can be
$M$ such positions for each control assignment. Parseval on the
control bits and \eqref{eq:envelope} give
\begin{equation}\label{eq:projection}
 \sum_{T\subseteq U_\gamma}
 \left(\wh F_\gamma(T)^2+
     \sum_{i\in\mathcal X_\gamma}\wh F_\gamma(T+i)^2\right)
 \le \frac{C}{N}\left(\eps_n^2+\frac{u^2}{n}\right)=o(1/N).
\end{equation}
Indeed the coefficients on the left are precisely those of the
conditional means just bounded, and at most one data bit per assignment
uses the weaker estimate.

\subsection{The remaining frequencies and the entropy}

It remains to control $B_\gamma$ on $\mathcal F_\gamma$.
Each other copy can supply at most $b+1$ of the $G_\gamma$ positions
in any one of its Fourier coefficients. We will approximate $B_\gamma$
by a sum of products of few copies. The same approximation for the
full OR will control its entropy.

\begin{lemma}\label{lem:tail}
Let $Z_{\mathcal A}=\sum_{\beta\in\mathcal A}W_\beta$.
For some $c_1>0$, uniformly over $\mathcal A\subseteq\Gamma$ and
integers $1\le d\le c_1\ln n$,
\[
 \E\left(B_{\mathcal A}-\sum_{k=0}^d(-1)^k
                      \binom{Z_{\mathcal A}}{k}\right)^2\le C^d/d!.
\]
\end{lemma}
\begin{proof}
First replace the count by $Y=\sum_{\beta\in\Gamma}\ind_{E_\beta}$,
which dominates $Z_{\mathcal A}$. After fixing all controls of $k$
distinct copies, at most $kNu^2/n$ other copies have controls meeting
the fixed positions. Each such event $E_\beta$ has conditional probability
at most $2^{bk}C/N$, by \eqref{eq:overlap}. The remaining events
have their original probabilities. For $0\le k<2c_1\ln n$ the sum
of these conditional probabilities is at most
$C(1+ku^2 2^{bk}/n)\le C'$ if $c_1$ is sufficiently small.
Thus, summing the joint probabilities of ordered tuples of distinct
events one position at a time,
\[
 \E\binom{Z_{\mathcal A}}j\le \E\binom Yj\le (C')^j/j!
 \qquad(0\le j\le 2c_1\ln n).
\]
Only control events were conditioned on in this count.

At a positive integer $z$ the absolute value of the truncated alternating
sum is $\binom{z-1}d$, and at zero it gives the correct value one.
For every nonnegative integer $z$,
$\binom zd^2\le 4^{2d}\sum_{j=d}^{2d}\binom zj$ by classifying two
$d$-subsets by their union. The stated estimate follows by taking
expectations and increasing $C$.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{prop:approx}]
Choose $D=\lfloor c_2\ln n\rfloor$ with $0<c_2\le c_1$ small enough
that $D(b+1)<r/3$. Apply \Cref{lem:tail} without copy $\gamma$.
Every term in the approximation is a linear combination of products
of at most $D$ other copies. Multiplying characters takes symmetric
differences of frequencies, so no frequency of those products contains
$r/3$ or more positions from $G_\gamma$. Thus
\[
 \sum_{R\in\mathcal F_\gamma}\wh B_\gamma(R)^2
 \le C^D/D!=n^{-\omega(1)} .
\]
The factorial beats every fixed power of $n$ since $D\asymp\ln n$.
All target frequencies are nonempty. Combining this estimate with
\eqref{eq:decomp} and \eqref{eq:projection} and summing over $N\le n^{h+1}$
copies proves \eqref{eq:approx}.

For the entropy bound, let $\mathcal L_d$ be the union of the
Fourier supports of all products of at most $d$ distinct copies,
including the empty product. Each copy
has support size at most $2^u(1+M)$, so $|\mathcal L_d|\le n^{C'd}$
for $d\ge1$. Applying \Cref{lem:tail} to $f=1-2B_\Gamma$ and using
Parseval gives
\[
 \Pr[S\notin\mathcal L_d]\le 4C^d/d!\qquad(1\le d\le D).
\]
Record the first $d\in\{1,\ldots,D\}$ for which $S\in\mathcal L_d$,
using $D+1$ if there is none. This index has entropy at most
$\ln(D+1)$ and expectation at most $1+4\sum_{d\ge1}C^d/d!=O(1)$,
by nesting. Conditional on an index $d\le D$, the sample has entropy
at most $C'd\ln n$. The exceptional index contributes at most
$(4C^D/D!)n\ln2=o(1)$. The entropy chain rule now gives $H(f)=O(\ln n)$.
\end{proof}

\section{The logarithmic cost and vanishing powers}\label{sec:log}

The examples in \Cref{thm:example} separate the cost of a first moment
from the cost of a logarithm. In fact, let $\psi:[0,\infty)\to[0,\infty)$
be nondecreasing with $\psi(t)/\ln t\to\infty$. By \eqref{eq:window},
\[
 \min_i\E[\psi(R_i(S))\mid i\in S]\ \ge\
 \frac{c\,\psi(c\sqrt n)}{\ln n}\ \longrightarrow\ \infty .
\]
Yet the expected cost $\ln(1+R_i^2)$ conditional on $i\in S$ is
bounded at every coordinate of these functions, as we now explain.

\subsection{The cost in an entropy induction}

Set $X_i=\ind_{\{i\in S\}}$, $d_i=H(X_i\mid X_{-i})$ and
\[
 e_i=\sum_{S\ni i:\,p_S>0}p_S\ln(1+R_i(S)^2),\qquad e=\sum_i e_i .
\]
The following is the erasure-entropy and prediction criterion of
Shmalo~\cite[Theorem~1 and Corollary~5]{Step},
\cite[Theorem~1(d)]{Forms}. We give the short argument in natural units
to identify the term that will be raised to a power.

\begin{lemma}\label{lem:log}
For each $i$, $e_i\le d_i\le e_i+I_i$, and $\sum_i d_i\le H(f)$.
The FEI conjecture is equivalent to a universal bound on $e/I$ over
all nonconstant signs. It is also equivalent to a universal bound
on $\min_{i:I_i>0}e_i/I_i$.
\end{lemma}
\begin{proof}
In the binary conditional entropy the contribution of $X_i=1$ is
$e_i$. For each $T$ avoiding $i$, with $a=\wh f(T)$ and $b=\wh f(T+i)$,
the contribution of $X_i=0$ is $a^2\ln(1+b^2/a^2)\le b^2$, interpreted
by continuity at $a=0$. The chain rule gives $\sum_i d_i\le H(S)$,
since conditioning each bit on all the other bits can only reduce
its entropy. This proves both necessary bounds, the second by averaging.

For sufficiency, recall the split in \eqref{eq:split}. The law of $S-i$
is the average of the two restricted Fourier laws. By the chain rule,
\[
 H(f)-\tfrac12\big(H(f^+)+H(f^-)\big)
   = d_i+\sum_{T:a^2+b^2>0}(a^2+b^2)\,
                 \phi\left(\frac{2ab}{a^2+b^2}\right),
\]
where $\phi(z)=\tfrac12((1+z)\ln(1+z)+(1-z)\ln(1-z))$.
Indeed the two conditional probabilities of the restriction sign
given $T$ are $(1\pm 2ab/(a^2+b^2))/2$.
On $[-1,1]$, $\phi(z)\le1-\sqrt{1-z^2}$ by comparing second
derivatives in the interior and then using continuity. Each summand
is at most $2\min(a^2,b^2)$. Thus the decrease is at most $e_i+3I_i$.
If every nonconstant sign admits an $i$ with $I_i>0$ and $e_i\le K I_i$,
induction gives $H(f)\le(K+3)I(f)$, using
$\tfrac12(I(f^+)+I(f^-))=I-I_i$ and the zero entropy of constant signs.
\end{proof}

For the examples in \Cref{thm:example}, transitivity gives
$e_i/I_i=e/I\le H(f)/I=O(1)$ for all $i$. Also
$\ln(1+t^2)\le t$ for $t\ge0$, by differentiation. Thus a universal
bound in Han's question would have sufficed in \Cref{lem:log}.

\subsection{A uniformity question}

For $n\ge2$, $I>0$ and $0<\theta\le1$ define
\[
 A_\theta(f)=\frac1I\E\sum_{i\in S}
 \big((1+R_i(S)^2)^{\theta/2}-1\big),\qquad
 b_\theta(n)=\frac{(1+n)^{\theta/2}-1}{\ln(1+n)} .
\]
For fixed $\theta$, \Cref{thm:moments} gives $A_\theta(f)=O_\theta(b_\theta(n))$,
since $(1+x^2)^{\theta/2}-1\le x^\theta$. On the examples in
\Cref{thm:example} the reverse bound holds with one constant for the
whole range. Indeed, for $0<c_1\le1$,
$(1+c_1 n)^{\theta/2}-1\ge c_1((1+n)^{\theta/2}-1)$ by concavity,
and we can use \eqref{eq:window} with $c_1=\min(c^2,1)$.

\begin{proposition}\label{prop:uniform}
For every nonconstant sign on $n\ge2$ variables and $0<\theta\le1$,
\begin{equation}\label{eq:uniform}
 \frac{\theta e}{2I}\le A_\theta(f)
       \le b_\theta(n)\left(\frac eI+C\right)
\end{equation}
with an absolute $C$. Consequently FEI is equivalent to
$A_\theta(f)\le C' b_\theta(n)$ with one constant for all $n,f,\theta$.
It suffices to require this only at $\theta=1/\ln(1+n)$.
\end{proposition}
\begin{proof}
Put $x=\ln(1+R_i^2)$ and $L_0=\ln(1+n)$. The lower bound follows from
$\exp(\theta x/2)-1\ge\theta x/2$. For $x\le L_0$, the chord from
zero to $L_0$ bounds this expression above by $b_\theta(n)x$.
For $x>L_0$, the excess above the value at $L_0$ is at most
$\theta(1+n)^{(\theta-1)/2} R_i$, by the tangent to $u^\theta$
at $u=\sqrt{1+n}$ and $\sqrt{1+R_i^2}-\sqrt{1+n}\le R_i$.
Summing and applying \eqref{eq:moment} at $\alpha=1$, the excess
after normalization is at most
\[
 C\frac{\theta(1+n)^{\theta/2}}{\ln n}\le C' b_\theta(n).
\]
The last inequality uses
$1-\exp(-\theta L_0/2)\ge\theta(1-\exp(-L_0/2))$
and $L_0/\ln n=O(1)$. This proves \eqref{eq:uniform}.
Under FEI, $e/I$ is bounded by \Cref{lem:log}. Conversely, at
$\theta=1/L_0$ we have $b_\theta(n)=(\sqrt{\mathrm e}-1)/L_0$,
so the lower bound gives a uniform bound on $e/I$.
\end{proof}

The dependence on the exponent enters the proof of \Cref{thm:moments}
in particular through the weight $(1+\ln u)^{(2-\alpha)/\alpha}$
for $u\ge1$. Its comparison with a constant times $u$ deteriorates as
$\alpha$ decreases. The fixed-power bounds leave the uniform estimate
in \Cref{prop:uniform}, and hence the general FEI conjecture, open.

\section*{AI assistance}
AI tools assisted with the mathematical exploration, proof development,
literature checks, drafting and revision of this manuscript. Separate AI
reviews examined the individual arguments and the complete paper. These
checks do not constitute external peer review or formal verification.

\clearpage
\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}